\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\rk}{rank}

\begin{document}
\title[Convex lattice sections]{Freiman Maps on Convex Lattice Sections}
\date{Preprint, 28 December 2026}
\begin{abstract}
Let \(A\) be a subset of an abelian group with \(|A|=n\) and \(|A+A|=Kn\).
Suppose \(A\) is Freiman isomorphic to the lattice points of a compact convex set after at most \(n(2K)^{-c}\) deletions, for a sufficiently large absolute constant \(c\).
We find a symmetric convex progression \(P\) of rank \(O(\log(2K))\) and size at least \(n(2K)^{-O(1)}\) such that \((2K)^{O(1)}\) translates of \(P\) cover \(A\).
The sixteenfold dilate of this same progression lies in \(A-A\), and each of its elements has at least \(n(2K)^{-O(1)}\) ordered difference representations.
Evaluation on the dilated body is injective and uses at most \(n\) parameters.
With no deletions, a translate of the entire dilate lies in \(A\).
The proof uses a partition into affine sections and integrates increments witnessed at common origins.
We also give a bound in terms of additive energy for injective Freiman maps and prove lattice recovery from sparse random samples and from sections with adversarial errors.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section{Introduction}

How much of a convex lattice section can one recover from its pair sums?
Suppose a large set \(T\subseteq A\) has all its differences in a progression \(P\).
Disjoint translates of \(T\) with centres in \(A\) fit in \(A+A\), so at most
\(|A+A|/|T|\) translates of \(P\) cover \(A\).
We will find \(T\) and \(P\) for which the addition of every element of \(P\)
also takes \(T\) into \(A\), up to a single set of missing points.
This gives a cover and a lower bound for the multiplicity of each difference
using the same lattice parameters.

A Freiman map preserves equalities of pair sums, including those with repeated summands.
A Freiman isomorphism is a bijection for which both directions are Freiman maps.
Let \(S=Q\cap\Lambda_0\) for a compact convex set \(Q\) and a full lattice \(\Lambda_0\).
An affine lattice is allowed by translation. Let \(B\subseteq S\) and let
\(f:B\to A\subseteq G\) be a bijection into an abelian group. Write
\[
 n=|A|\ge1,\qquad K=|A+A|/n,\qquad h=|S\setminus B|.
\]
All logarithms are natural unless a base is indicated.

For a lattice \(L\) of rank \(r\), a compact symmetric convex body \(U\)
in its span and a homomorphism \(\phi:L\to G\), put
\[
 P[t]=\phi(tU\cap L)\quad(t>0),\qquad P=P[1].
\]
We call \(P\) a symmetric convex progression of rank \(r\).
The parameter count at scale \(t\) is \(|tU\cap L|\). The presentation is
\(t\)-proper if \(\phi\) is injective on these parameters.
In particular \(P[t]\) denotes a dilation of the body, which can contain
more points than the sum of \(t\) copies of \(P\) for integral \(t\).

\begin{theorem}\label{main}
Suppose \(f\) is a Freiman isomorphism and \(h\le n(2K)^{-c}\) for a sufficiently
large absolute constant \(c\). There is a \(16\)-proper symmetric convex
progression \(P\) of rank \(O(\log(2K))\) such that
\begin{equation}\label{size}
 n(2K)^{-O(1)}\le |P|,\qquad
 |2U\cap L|\le |16U\cap L|\le \left\lfloor\frac{n+h+1}{2}\right\rfloor\le n .
\end{equation}
There are sets \(X,T\subseteq A\) and \(J\subseteq G\setminus A\) with
\begin{align}
 &A\subseteq X+P,\qquad |X|\le Kn/|T|\le (2K)^{O(1)},\label{cover}\\
 &T-T\subseteq P,\qquad T+P[16]\subseteq A\cup J,\qquad |J|\le h.\label{origins}
\end{align}
Every \(p\in P[16]\) satisfies
\begin{equation}\label{popular}
 |\{x\in T:x+p\in A\}|\ge |T|-h\ge n(2K)^{-O(1)} .
\end{equation}
In particular \(P[16]\subseteq A-A\). If \(h=0\), then \(x+P[16]\subseteq A\)
for every \(x\in T\).
\end{theorem}

The same \(P\) thus lies in the difference set, covers \(A\) by polynomially
many translates and has at most \(n\) doubled parameters.
The exceptional set \(J\) is common to all origins and all shifts.
For example, given any finite \(F\subseteq P[16]\), at least
\(|T|-h|F|\) points \(x\in T\) satisfy \(x+F\subseteq A\).
Indeed, for each \(p\in F\) the excluded origins lie in \(J-p\).
The group \(G\) may have torsion. The bounds are independent of the
dimension, centre and eccentricity of \(Q\).

For general small doubling the covering bound of Raghavan
\cite[Theorem 1.4]{Rag} has logarithmic cost
\(O(\log(3K)\log\log(3K))\). The choice of convex bodies matters here.
Lovett and Regev \cite{LR} exhibit an obstruction to covering by boxes.

An injective Freiman map can create new sum coincidences. The next
theorem measures the cost using the additive energy of the source,
\[
 E(B)=|\{(x,y,x',y')\in B^4:x+y=x'+y'\}|.
\]
\begin{theorem}\label{forward}
Suppose \(f\) is a Freiman map. Set
\[
 D=\log(2K)+\log(n^3/E(B)).
\]
If \(h\le ne^{-cD}\) for a sufficiently large absolute \(c\), the
conclusions of Theorem~\ref{main} hold with \(\log(2K)\) replaced
by \(D\) in the rank bound and \(2K\) replaced by \(e^D\) in the
polynomial bounds. In particular
\[
 |X|\le e^{O(D)},\qquad |P|\ge |T|\ge h+ne^{-O(D)} .
\]
One may replace \(D\) throughout by
\[
 2\log(2K)+H(Y+Z\mid f(Y)+f(Z)),
\]
where \(Y,Z\) are independent and uniform on \(B\).
\end{theorem}
Indeed \(f(Y)+f(Z)\) is determined by \(Y+Z\). Comparing collision
entropy with Shannon entropy gives
\[
 \log\frac{n^3}{E(B)}
 \le H(Y+Z)-\log n
 \le \log K+H(Y+Z\mid f(Y)+f(Z)).
\]
For an isomorphism the conditional entropy vanishes, proving
Theorem~\ref{main} from Theorem~\ref{forward} after adjusting \(c\).

The proof finds a symmetric section around a lattice point \(b\) which
may itself have been deleted. Many nearby origins witness each proposed
increment. Using a common origin for two increments proves injectivity,
and using three surviving sites proves local addition. A covering-radius
bound then allows us to integrate the increments on the entire lattice
of the section. Sections~\ref{sec:random} and~\ref{sec:edits} study
when the pair equalities alone determine the entire original lattice.

\section{An affine section which covers its direction space}

We need an estimate independent of the bit length of the input. The geometric ingredients are due to Song and Zhang \cite[Sections 3.6--3.9]{SZ}. The same section potential and the branching, enlargement and stretching estimates occur in the first algorithm of Letwin, Reis and Rothvoss \cite[Lemmas 2.3--2.5]{LRR}. We give an existence proof using exact extremizers and an antichain of sections. This lets us omit precision, oracle and success-probability assumptions entirely.

\begin{lemma}\label{tree}
Let \(Q_1\) be a compact convex set in the span of a rank-\(r\) lattice \(L\), with at least one lattice point. Its lattice sites admit a partition into at most \(e^{O(r)}\) sets of the form \(Q_1\cap (x+V)\cap L\), where \(x\) is one of the sites, \(V\) is a lattice-rational subspace, and
\[
              (L\cap V)+((Q_1-x)\cap V)=V .
\]
\end{lemma}

\subsection{The geometric estimates}
Use lattice coordinates, so \(L=\Z^r\). At an occupied node use a lattice site as origin, let \(V\) be the current rational direction space and \(\Theta\) the translated section. Put \(G_0=L\cap V\). Split the coordinates into a visible quotient \(\Gamma:V\to W\) with rational kernel \(E\), and hidden coordinates on \(E\) with metric given by an invertible linear map \(F\). Write
\[
 Y=\Gamma\Theta,\qquad \Lambda=\Gamma G_0,\qquad
 R=G_0\cap E,\qquad T=(FR)^* .
\]
The dual here and below is in the actual span. For a fixed linear splitting, let \(\Theta_y\) denote the fibre in the hidden coordinates. Set
\[
 f(y)=\int_E e^{-\pi\operatorname{dist}(z,F\Theta_y)^2}\,dz,\qquad
 \mathcal N=\sup_{\Sigma,\theta}
 \frac{\int_{\theta+\Sigma}f}{\det(\Lambda\cap\Sigma)} .
\]
The empty fibre has weight zero. The supremum runs over \(\Lambda\)-rational subspaces of \(W\) and their translates, including points. Every nonempty fibre has weight at least one by comparison with a singleton. The normalized section integrals are invariant under visible changes of coordinates, and a change of splitting only translates the hidden fibres. These are \cite[Definitions 2.5--2.6 and Lemmas 3.7--3.11]{SZ}.

For any lattice \(D\) and threshold \(b>0\), maximize
\[
             \rk M\log b-\log\det M,\qquad M\le D ,
\]
including \(M=0\) with determinant one. At each rank a minimum
covolume exists by discreteness of the corresponding exterior power
of \(D\). Saturation shows \(M=D\cap P_b\) for its span \(P_b\).
Write \(\det(N)^{1/\rk N}\) for the root determinant of a nonzero
lattice \(N\). Every nonzero sublattice of the orthogonal quotient
by \(M\) has root determinant at least \(b\), by lifting. Every
nonzero orthogonal quotient of \(M\) by a primitive sublattice has
root determinant at most \(b\), by comparison with that sublattice.
These are the two block conditions of \cite[Lemma 3.56]{SZ}, here
with factor one. If \(b<b'\), then \(P_b\subseteq P_{b'}\).
Otherwise projection of \(M\) off \(P_{b'}\) is a nonzero lattice of
root determinant at most \(b\), since that projection factors through
a quotient followed by an injective contraction. This contradicts the
first condition at \(b'\).

We state the particular geometric bounds used in the proof. In a full-dimensional section normalize the covariance of the visible law proportional to \(f\) to the identity, with the convention that this is vacuous when \(W=0\).
\begin{enumerate}
\item Choose a block of \(\Lambda^*\) at a sufficiently large absolute threshold \(a\). If its dimension is \(j>0\), fix the projection of \(y\) on this block to each occupied lattice value. The sum of the resulting section potentials is at most \(U^j\mathcal N\) for an absolute \(U\), by \cite[Lemma 3.41]{SZ}, including its arbitrary-shift assertion. If the dimension is zero, \(\Lambda+Y/2=W\), the full normalized integral realizes \(\mathcal N\), and every proper section contributes at most \(\mathcal N/4\), by Lemmas 3.38--3.40.
\item Revealing the projection of \(Fk\), for hidden coordinate \(k\), onto the block of \(T\) at an absolute threshold \(b_0\) of dimension \(j\) increases \(\mathcal N\) by at most \(U^j\), enlarging \(U\) if necessary. The new hidden dual is the orthogonal quotient. Restricting to an affine lattice hyperplane cannot increase \(\mathcal N\), and removes at most one hidden rank by an orthogonal quotient. See \cite[Lemmas 3.42--3.45]{SZ}. These bounds use just the two block conditions, so apply also to the exact maximizers.
\item In the joint law of \((y,z)\) proportional to the integrand defining \(f\), let \(Z\) be \(z\) minus its nearest point in \(F\Theta_y\), and let \(M_0=I-2\pi\E ZZ^t\). This matrix lies between zero and the identity. Stretching \(F\) by \(e^s\) along a unit vector \(u\) multiplies \(f\) pointwise on its support by a factor in \([1,e^s]\), and increases \(\log\int f\) by at most \(s u^t M_0 u+3s^2\) for \(0<s<1/10\). For nested blocks \(0=P_0\subseteq\cdots\subseteq P_N=E\) of \(T\) at thresholds \(b_j\), if \(0<h_j<1\) and \(M_0|_{P_j}\succeq h_j I\) for every \(j\ge1\) as quadratic forms, then
\[
      \mu(\Theta_{\E y},R)\le\sum_{j=1}^N \frac{17.1}{b_{j-1}h_j^{3/2}} .
\]
Here \(\mu(B,R)\) denotes the infimum of \(t\) for which \(R+tB\) covers its ambient space. These assertions are \cite[Lemmas 3.46--3.49]{SZ}. In the last bound we included nonnegative terms at repeated blocks. The required lower determinant bounds on the projected lattices follow from the first block condition.
\end{enumerate}

\subsection{A finite tree with controlled terminal count}
\begin{proof}[Proof of Lemma~\ref{tree}]
At the root all coordinates are hidden. Take \(F=\psi I\), where \(0<\psi<1\) is so small that the scaled body lies in \([-1/(10r),1/(10r)]^r\), treating rank zero separately. Thus \(\mathcal N\le(1+1/(5r))^r<2\) by product integration. Put
\[
 b_j=b_0\,4^j,\quad h_j=(j+1)^{-3}\quad (j\ge1).
\]
Choose \(b_0\ge4\) large enough for the infinite sum in the third bound to be at most \(1/2\), and fix \(N\ge1\) with \(b_N>1/\psi\). Each hidden lattice \(R\) is a primitive section of \(\Z^r\), so its dual is generated by projections of the standard unit vectors. Every restricted or expanded metric dominates the original \(\psi\)-metric. Consequently \(T\) has generators of length at most \(1/\psi\), and the residual determinant bound forces \(P_N=E\).

At each completed node every nonzero sublattice of \(T\) will have determinant at least one. Write
\[
 K_j(T)=\max_{M\le T}\{\rk M\log b_j-\log\det M\},\qquad
 k(T)=\sum_{j=1}^N(h_j-h_{j+1})K_j(T),
\]
putting \(h_{N+1}=0\) in this finite sum. We have \(0\le k(T)\le C r\) for an absolute \(C\), since \(\sum_j (h_j-h_{j+1})\log b_j\) is bounded by summation by parts. Passing to an orthogonal quotient of rank loss \(l\) decreases \(k\) by at most \(Cl\). Indeed, project each maximizer. The determinant of its intersection with the removed space is at least one. By orthogonal factorization followed by contraction, projection cannot increase its determinant.

In dimension zero stop. If \(\Theta\) is lower-dimensional, restrict to a proper rational affine hyperplane containing all its sites, available by taking their affine span. If this shrinks the hidden kernel, immediately reveal its block at \(b_0\) in the restricted metric, possibly zero. The completed dual has the stated determinant bound. Charge the loss of \(k\) once for the combined orthogonal quotient, since an intermediate quotient might have small determinants.

In full dimension first use the visible block in the first bound. A nonzero block branches on its occupied values, preserving the hidden dual. If the visible block is zero, reveal a nonzero hidden block at \(b_0\) if there is one. This too restores the determinant bound. If both blocks are zero, use the third bound with the nested maximizing blocks just defined. When all inequalities hold, the visible body and a hidden fibre both cover at half scale. Covering at the limiting scale follows by compactness, translating first to contain zero. For any proposed target subtract half the visible location of that fibre from the visible target, then use the visible covering and lift the resulting terms. Correct the residual in the hidden fibre. The two half-body terms sum to a point of \(\Theta\) by convexity. Thus \(G_0+\Theta=V\), and the node is terminal. This includes the case of zero hidden dimension.

Otherwise take a violating unit vector \(u\in P_w\), and stretch along it by \(e^s\) with \(s=h_N/10\). Before stretching all nonzero sublattices of \(T\) have determinant root at least \(b_0\), so they retain determinant root at least one. For each \(j\ge w\) a chosen maximizing span contains \(u\). Its covolume contracts by \(e^{-s}\) on the dual side, while no other covolume increases. Hence \(k\) gains at least \(sh_w\). Since proper sections were smaller by a factor at least four and \(e^s<2\), the full integral still realizes \(\mathcal N\). Its log increase is at most \(sh_w+3s^2\le4sh_w\).

Set \(a'=r-\dim E\), \(\lambda=r-\dim V\). The weight
\[
             \mathcal N e^{-4k(T)}(U e^{4C})^{-(a'+\lambda)}
\]
bounds the sum of child weights by the estimates just proved, taking \(U\ge1\). Each non-stretch transition strictly increases \(a'+\lambda\le2r\). Total decreases of \(k\) along any path are at most \(Cr\) since all hidden rank losses sum to at most \(r\). Every stretch increases it by at least \(h_N^2/10>0\), so depths are bounded. Branching is finite. Each terminal weight is at least \(e^{-O(r)}\) by the point-section estimate. Summing over the terminal antichain gives at most the root weight, at most two, regardless of depth. Distinct branches partition the sites by exact projection values. Restriction, revelation and stretch never remove a site from its branch. This proves the lemma.
\end{proof}

\section{Integrating observed increments}
For a full lattice \(L\) in a real vector space \(V\) with symmetric convex unit ball \(C\), let \(\mu(C,L)\) be the least \(\mu\) with \(L+\mu C=V\).
\begin{lemma}\label{nerve}
Suppose \(\mu(C,L)\le1/2\) and write \(D_0=C\cap L\). If \(g:D_0\to G\) is additive whenever \(u,v,u+v\) all lie in \(D_0\), then it extends uniquely to a homomorphism on \(L\).
\end{lemma}
\begin{proof}
Slightly enlarge \(C\) without adding lattice points, possible by discreteness. The open translates of half the enlarged body centred at the lattice sites cover \(V\). Two intersect exactly when the difference of the centres lies in \(D_0\), by symmetry and the midpoint test. This is a locally finite good cover of a contractible space, so its nerve is connected and simply connected by the nerve theorem. Label the oriented edge \(x\to y\) by \(g(y-x)\). Local addition gives zero around triangles and antisymmetry under reversal. Edge sums therefore depend only on endpoints. Summing from zero defines the extension, which is additive by translation invariance. Connectivity gives generation by the edge differences and hence uniqueness.
\end{proof}

\section{A large set of origins}
\subsection{From energy to a symmetric section}
We record Petridis's growth estimate used here and in
Section~\ref{sec:random}. Given finite nonempty sets \(A_0,B_0\),
choose a nonempty \(Z\subseteq A_0\) minimizing
\(\lambda=|Z+B_0|/|Z|\). Then for every finite \(F\),
\begin{equation}\label{growth}
 |Z+B_0+F|\le\lambda|Z+F|.
\end{equation}
Add the translates \(Z+t\), \(t\in F\), in any order. If \(Z'+t\)
is the part of \(Z+t\) already covered, at most
\(|Z+B_0|-|Z'+B_0|\le\lambda(|Z|-|Z'|)\) sums are new.
Summing gives \eqref{growth}.

Here is the form of the Balog--Szemer\'edi--Gowers theorem
\cite[Theorem 2.31]{TV} that we need, with the energy loss made explicit.
\begin{lemma}\label{energy}
Write \(\alpha=E(B)/(2n^3)\). Some \(B_0\subseteq B\) has
\(|B_0|\ge\alpha n/2\) and \(|B_0+B_0|\le\alpha^{-O(1)}|B_0|\).
\end{lemma}
\begin{proof}
Join \(x,y\) in two copies of \(B\) if their difference occurs at least
\(\alpha n\) times. There are at most \(n/\alpha\) such differences.
The discarded differences contribute at most \(\alpha n^3\) to the
sum of squared multiplicities, which equals \(E(B)\).
Since no multiplicity exceeds \(n\), at least \(\alpha n^2\) edges remain.

Put \(\beta=\alpha^2/100\). Call an ordered pair on the left bad if
it has fewer than \(\beta n\) common neighbours. For the neighbourhood
\(R\) of a uniform right vertex, the expected number \(b(R)\) of bad
pairs in \(R^2\) is at most \(\beta n^2\), while
\(\E |R|^2\ge\alpha^2n^2\). Choose \(R\) with
\[
 |R|^2-50b(R)\ge\alpha^2n^2/2.
\]
Removing vertices with more than \(|R|/5\) bad partners leaves
\(B_0\) of size at least \(9|R|/10\). For any two of its vertices,
at least \(|R|/2\) intermediate vertices in \(R\) form good pairs
with both. This gives at least \((|R|/2)(\beta n)^2\) walks of
length four between the two vertices.

Fix one ordered endpoint pair for each difference in \(B_0-B_0\).
The four edge labels, oriented from left to right, determine the
difference by their alternating sum. They therefore determine the
chosen endpoints and then the whole walk. Thus
\[
 |B_0-B_0|\,(|R|/2)(\beta n)^2\le (n/\alpha)^4 .
\]
In \eqref{growth} take \(A_0=-B_0\) and \(F=B_0\). Then
\(|B_0+B_0|\le |Z+B_0+B_0|\le\lambda^2|Z|\), with
\(\lambda\le |B_0-B_0|/|B_0|\). This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{forward}]
Since \(\alpha\ge e^{-D}\), Lemma~\ref{energy} gives a subset of \(B\)
of size at least \(ne^{-O(D)}\) with doubling \(e^{O(D)}\).
Use lattice coordinates on \(\Lambda_0\). The weak dimension theorem
of Green, Manners and Tao \cite[Corollary 1.12]{GMT} and Gowers,
Green, Manners and Tao \cite[Theorem 1.3]{GGMT} gives a further
subset \(B_1\) of size at least \(ne^{-O(D)}\) and affine dimension
\(r=O(D)\). Its sumset still has size at most \(ne^{O(D)}\).

Write \(\Lambda_0\cap\operatorname{aff}(B_1)=x_0+L\). Select a largest class of \(B_1\) modulo \(2L\), losing at most \(2^r\). Some pair sum on this class has at least \(ne^{-O(D)}\) ordered representations by averaging over the sumset. Its midpoint \(b\) belongs to \(x_0+L\), and to \(Q\) by convexity. For each representation both \(b+z\) and \(b-z\) are in \(B_1\). Take the convex hull \(C\) of the signed offsets and restrict to its span, replacing \(L\) by the lattice in that span. Then \(C\) is symmetric and rational in lattice coordinates, \(b+C\subseteq Q\), and \(C\cap L\) has at least \(ne^{-O(D)}\) points.

Take a largest class in \(C\cap L\) modulo \(256L\), subtract a member and divide by \(256\).
This injects the class into \((C/128)\cap L\), with a loss of at most \(256^r\).
Apply Lemma~\ref{tree} to \(C/128\). A piece with direction \(V\)
contains at least \(ne^{-O(D)}\) sites. Put \(L'=L\cap V\),
\(C'=C\cap V\) and \(U=C'/32\). Subtract the site supplied by the
lemma from the entire piece. Its translated body lies in \(C'/64\),
so the counting and covering conclusions give
\[
 Z_0=(U/2)\cap L',\qquad N_0=|Z_0|\ge ne^{-O(D)},\qquad L'+U/2=V.
\]
In dimension zero \(Z_0=\{0\}\). Since \(D\ge\log 2\), choose the absolute
constant in the deletion hypothesis so that \(h<N_0/10\).

\emph{Common origins.}
Put \(W=16U\cap L'\). For any \(u,v\in W\) and any \(z\in Z_0\),
\[
                 b+z,\qquad b+z+u,\qquad b+z+v
\]
belong to \(S\), since \(U/2+16U\subset C'\). At least \(N_0-3h\)
choices of \(z\) put all three sites in \(B\).
For \(u\in W\) define \(g(u)=f(y+u)-f(y)\) using any observed pair.
Such a pair exists by taking \(v=0\), and
\((y+u)+y'=(y'+u)+y\) proves independence of the pair.
At a common surviving origin \(y=b+z\) we have
\[
 g(v)-g(u)=f(y+v)-f(y+u).
\]
For \(u\ne v\) this is nonzero, proving injectivity on \(W\).
Whenever \(v-u\in W\) the right side equals \(g(v-u)\),
which proves local addition. Since \(\mu(16U,L')\le1/32\),
Lemma~\ref{nerve} extends \(g\) to a homomorphism \(\phi:L'\to G\).
Thus the progression \(P=\phi(U\cap L')\) is \(16\)-proper.

\emph{The parameter count.}
We have \(b+W+W\subseteq S\), since \(32U=C'\).
Order \(W=\{w_1<\cdots<w_m\}\) by a translation-invariant order on
the free lattice. The sums \(w_1+w_i\) followed by \(w_j+w_m\)
for \(j\ge2\) form a strictly increasing list. Consequently
\[
 2|W|-1\le |W+W|\le n+h .
\]
Since \(h<n\) is integral, this gives the upper bounds in \eqref{size}.

\emph{A single exceptional set.}
Let \(Z=\{z\in Z_0:b+z\in B\}\) and \(T=f(b+Z)\).
Since \(Z-Z\subseteq U\cap L'\), every difference between two of
these origins is witnessed. Thus \(T-T\subseteq P\), and
\(f(b+z)-\phi(z)\) has a common value \(a\) for all \(z\in Z\).
For \(z\in Z\) and \(w\in W\) we have
\[
 f(b+z)+\phi(w)=a+\phi(z+w).
\]
The site \(b+z+w\) lies in \(S\). If it survives, the left side
equals \(f(b+z+w)\) by the definition of \(g(w)\). Otherwise the
right side depends only on the deleted site, even when it is reached
from several origins. Hence
\[
 (T+P[16])\setminus A
 \subseteq \{a+\phi(d-b):d\in(S\setminus B)\cap(b+L')\}.
\]
Taking \(J\) to be the left side gives \eqref{origins}. For each
\(p\in P[16]\) the map \(x\mapsto x+p\) takes the unsuccessful
origins injectively into \(J\). This proves \eqref{popular} since
\(|P|\ge |T|\ge N_0-h\).

Finally choose \(X\subseteq A\) maximal with the translates \(x+T\)
pairwise disjoint. They lie in \(A+A\), giving \(|X||T|\le Kn\).
By maximality every \(y\in A\) belongs to \(X+T-T\subseteq X+P\),
which proves \eqref{cover}.
\end{proof}

\subsection{The surviving sites in each translate}
For an isomorphism, even points mapped from outside the section cannot
fill a hole in the translated progression.
\begin{cor}\label{holes}
In Theorem~\ref{main} one can take \(L'\le\Lambda_0\) as the
parameter lattice so that for every \(y\in f^{-1}(T)\), writing
\(W=16U\cap L'\), we have \(y+W\subseteq S\) and
\[
 A\cap(f(y)+P[16])=f\bigl(B\cap(y+W)\bigr).
\]
The map \(y+w\mapsto f(y)+\phi(w)\) is a Freiman isomorphism on this
entire lattice section and agrees with \(f\) on every surviving site.
\end{cor}
\begin{proof}
For \(w\in W\), the equality \(f(y+w)=f(y)+\phi(w)\) holds whenever
\(y+w\in B\). Conversely, suppose \(f(y)+\phi(w)=f(y')\) for
\(y'\in B\). Take a pair \(q,q+w\in B\) witnessing \(g(w)\).
Then \(f(y')-f(y)=f(q+w)-f(q)\). The inverse Freiman map gives
\(y'=y+w\), proving the intersection identity.

To check the inverse on the whole section, take \(u,v,u',v'\in W\)
with \(\phi(u)-\phi(v)=\phi(u')-\phi(v')\).
Choose a common surviving origin \(q\) for \(u,v\) and another
\(q'\) for \(u',v'\), as in the proof of Theorem~\ref{forward}. Then
\[
 f(q+u)-f(q+v)=f(q'+u')-f(q'+v').
\]
Applying \(f^{-1}\) to the cross sums gives \(u-v=u'-v'\).
The forward implication follows from additivity of \(\phi\).
\end{proof}

\subsection{Other dilation factors}
\begin{cor}\label{scale}
For any real \(s\ge1\) the progression in Theorem~\ref{main} may be
rescaled to a progression \(P_s\) of the same rank \(r\), proper at
scale \(2s\) with at most \(n\) parameters there, such that
\[
 P_s[2s]=P[16],\qquad
 |P_s|\ge\frac{|P|}{(1+s/4)^r}.
\]
At most \(|X|(1+s/4)^r\) translates of \(P_s\) cover \(A\).
The origins and the multiplicity bound in \eqref{popular} are unchanged
at scale \(2s\). The same assertions hold in Theorem~\ref{forward}.
\end{cor}
\begin{proof}
Take \(P_s[t]=P[8t/s]\). Pack disjoint translates of the relative
interior of \(4U/s\) maximally at sites in \(U\cap L'\). Their union
lies in \((1+4/s)U\), so volume comparison bounds their number by
\((1+s/4)^r\). By maximality the translates of \(8U/s\) at the same
centres cover \(U\cap L'\). Applying \(\phi\) gives both bounds.
\end{proof}

\section{Exact recovery from sparse samples}\label{sec:random}
This section is independent of Lemma~\ref{tree}. Conlon and Gowers \cite[Theorem 1.2]{CG} state their extension
theorem for a random subset of an entire finite abelian group of
order \(N\), with arbitrary abelian targets, at the smaller scale
\(C N^{-2/3}(\log N)^{1/3}\). Our domain is a lattice section
with boundary, and the extension must recover increments in the
underlying free lattice.

Let \(C=-C\) be a compact convex unit ball, \(\Lambda\) a lattice of rank \(d\) in its span, \(\mu=\mu(C,\Lambda)\), and \(A=C\cap\Lambda\) of size \(n\). For \(0<r\le1\) set \(D=rC\cap\Lambda\). In this section \(B\subseteq A\) is the observed subset.
\begin{prop}\label{recover}
Suppose \(\mu\le r/2\), \(D\subseteq B-B\), and the graph joining observed pairs of difference in \(D\) is connected. Suppose for each \(u,v,u+v\in D\) the increments \(g(h)=f(x+h)-f(x)\) of every Freiman map on \(B\) satisfy \(g(u)+g(v)=g(u+v)\). Then each such map extends uniquely to an affine homomorphism on \(\Lambda\). The anchored group of the observed table is isomorphic to \(\Lambda\). For \(K_B=|B+B|/|B|\),
\[
 d\le 6\log_2 K_B,\qquad
 |C_{\rm obs}\cap\Lambda|\le(1+4/r)^d K_B^2|B|,
\]
where \(C_{\rm obs}\) is the symmetric convex hull of the labels relative to any observed basepoint.
\end{prop}
\begin{proof}
Parallelograms make \(g\) well defined. Lemma~\ref{nerve} applied with unit ball \(rC\) gives the linear part, and connectivity fixes the constant. Every increment in \(D\) occurs, and these generate the lattice. For the assertion about the group take one generator per observed vertex, pin the basepoint to zero, and quotient by all observed pair relations. Evaluation of these generators at their actual offsets maps onto \(\Lambda\). Applying the extension theorem to the universal labels gives the inverse on both sets of generators.
For the growth estimates, take \(A_0=B_0=B\) in \eqref{growth}.
Then \(|Z+jB|\le K_B^j|Z|\) for \(j=1,2\). For each \(u\in jB-B\)
fix one representation \(u=v-w\). The pairs \((v+z,w+z)\) for
\(z\in Z\) are distinct across all choices of \(u,z\), giving
\[
 |jB-B|\,|Z|\le |Z+jB|\,|Z+B|\le K_B^{j+1}|Z|^2 .
\]
Every class modulo \(2\Lambda\) meets \(D\). Round a representative divided by two to within \(r/2\) of the lattice, subtract and double. Let \(B_0\) be a largest parity fibre in \(B\). Translating it by one point of \(D\) per parity gives disjoint sets in \(2B-B\), so \(2^d |B_0|\le K_B^3 |B|\). For \(X,X'\) independent uniform on \(B\), their sum and difference share the same parity, and together determine the pair. Hence
\[
 H(X\bmod2)\le H((X+X')\bmod2)\le I(X+X';X-X')\le3\log K_B
\]
by \(|B-B|\le K_B^2|B|\). But \(H(X\bmod2)\ge\log(|B|/|B_0|)\ge d\log2-3\log K_B\), proving the rank bound. A maximal set of lattice centres in \(2C\) with disjoint open translates of \(rC/2\) has at most \((1+4/r)^d\) elements by volume. Maximality covers \(2C\cap\Lambda\) with that many lattice translates of \(D\). Finally \(|D|\le |B-B|\le K_B^2|B|\), proving the count, since the observed hull lies in \(2C\).

\end{proof}
For instance, in the unpunctured case \(B=A\) and \(\mu\le1/2\), take \(r=1\). Triples with origin zero witness all additions and every point is joined to zero. Every parity occurs in \(A\), so translating a largest parity class inside \(A+A\) gives \(2^d|B_0|\le K_B n\). Symmetry gives \(|A-A|=|A+A|\) in the entropy estimate. Thus \(d\le3\log_2 K_B\).

\begin{theorem}\label{random}
Suppose \(n\to\infty\), \(d=o(\log n)\) and \(\mu\le1/128\). For fixed \(0<\epsilon<1/2\) retain each point independently with probability \(\theta=n^{-1/2+\epsilon}\). With probability tending to one the hypotheses of Proposition~\ref{recover} hold with \(r=1/4\). In particular all abelian targets have the stated extension property on the same sample.
\end{theorem}
\begin{proof}
For the lattice counts, choose a measurable fundamental cell contained in \(\mu C\), by translation-equivariant nearest-lattice-point selection up to ties (a fixed lattice basis supplies a translation-invariant lexicographic tiebreak among finitely many minimizers). With lattice determinant \(v\), \(n\le (1+\mu)^d\operatorname{vol}(C)/v\). Every translate of \(s C\), \(s>\mu\), contains at least \((s-\mu)^d\operatorname{vol}(C)/v\) lattice points by covering its smaller concentric copy with the cells of the lattice points inside it.

For each \(z\in A\), the region \((1-1/32)z+C/32\) lies inside \(C\) and within \(C\)-distance \(1/16\) of \(z\). It contains at least \(64^{-d}n\) lattice points by the same count. By a union bound, the probability of missing any such region is at most \(n\exp(-\theta 64^{-d}n)=o(1)\). Every point \(y\in C\) lies within \(2\mu\) of a lattice site of \(A\), by rounding \((1-\mu)y\). Thus the sample is a \((2\mu+1/16)\)-net of \(C\). Subdivide the segment between any two survivors into sufficiently small steps and approximate the subdivision by survivors. This gives connectivity since \(2(2\mu+1/16)<1/4\).

\emph{Filling a relation.} Fix \(u,v,u+v\in D=(C/4)\cap\Lambda\). Triangulate an abstract triangle with outer corners labelled \(0,u,u+v\). Start by inserting one interior vertex and joining it to the corners. Continue splitting any one inner face into three until there are \(F\) inner faces, with \(3F\epsilon>1/2\). The number of interior vertices is \((F-1)/2\). For each interior vertex \(i\) choose a label \(z_i\in(C/4)\cap\Lambda\), and for each inner face \(f\) choose an independent translation parameter \(x_f\in(C/2)\cap\Lambda\). The three points requested by face \(f\) are \(x_f+z_i\) at its corners, using the fixed labels on the boundary. All requested points lie in \(A\). Labels can coincide. The abstract triangulation supplies the orientations even in that case.

If all these points survive, each face gives a genuine triangle of observed differences. For any Freiman map on the survivors, the increment \(g(h)\) is well defined on their difference set by the parallelogram argument in Proposition~\ref{recover}. Sum the triangle identities over all oriented inner faces. Shared edges cancel even though adjacent faces may use different physical translations. This proves \(g(u)+g(v)=g(u+v)\) and witnesses all three increments. A filling for every pattern therefore suffices for Lemma~\ref{nerve}.

\emph{Overlap count.} Use a distinct sampling colour for each of the \(3F\) face-corner incidences, retaining each lattice point independently in each colour with probability \(\rho=\theta/(3F)\). The union is contained in a Bernoulli \(\theta\) sample under a monotone coupling. A successful placement requests its point in the designated colour at each incidence. There are \(m=(3F-1)/2\) free lattice parameters. The cell bound above gives at least \(n^m\exp(-O_F(d))\) placements. Write \(M\) for the actual number.

Identify all three boundary vertices to a root in the bipartite graph of inner faces and their corners. This rooted multigraph has \(m+1\) vertices and \(3F\) edges. For any nonempty subset \(S\) of its edges, write \(r(S)\) for its graphic rank, the number of vertices minus the number of components counting isolated vertices. Once one placement is fixed, at most \(n^{m-r(S)}\) others match its requests on \(S\). Indeed, each matched incidence imposes \(\delta x_f=-\delta z_i\), and the root displacement is zero. In each component away from the root, one parameter determines all others and has at most \(n\) possible values. The equations hold in the integral lattice.

Write \(E\) for the full edge set. The combinatorial estimate driving the argument is
\[
  2r(S)\ge |S| \quad(\varnothing\ne S\subsetneq E),\qquad
  2r(E)=|E|-1 .
\]
To see it, reinsert the outer triangular face as one extra face of the spherical triangulation and take the bipartite incidence graph of all faces and vertices. This is a simple planar quadrangulation. Every four-cycle bounds a face on one side. Its two triangle nodes share two distinct corners, so those triangles are the two faces on the common edge. The boundary face is distinct from every inner face since there was at least one subdivision.

For a component of \(S\) away from the root, ordinary planar bipartite counting gives at most twice its graphic rank in edges (also for a single edge). For the root component, let \(q\) be its number of vertices other than the root. Split the root back into the three outer corners and add the outer face node and its three spokes. This produces a connected simple planar bipartite subgraph on \(q+4\) vertices with three added edges. Thus the original component has at most \(2q+1\) edges. Equality forces all faces of the augmented subgraph to have boundary length four. In this equality case their boundaries are four-cycles. A connected simple plane graph with at least four vertices achieving \(2v-4\) edges and containing a vertex of degree three cannot have a bridge (splitting at a bridge and applying the planar bound on each side gives strict inequality, also for singleton and two-vertex sides). Each of the four-cycles is facial on one side in the full incidence graph. The augmented subgraph has more than a single cycle, so its empty side must be that facial side. Consequently all its faces are faces of the full incidence graph, and it is the entire graph. Equality \(2q+1\) can therefore hold only for \(S=E\). For the full set the count follows from the connected graph's \(m+1\) vertices and \(2m+1\) edges.

\emph{Probability.} The expected number of coloured fillings is \(\lambda=M\rho^{3F}\). Let \(\Delta_*\) denote the sum of joint probabilities over ordered
pairs of placements sharing at least one request, including the diagonal.
Group two placements by their exact nonempty set \(S\) of coinciding requests. Independence across colours makes their joint probability \(\rho^{6F-|S|}\). Hence
\[
 \frac{\Delta_*}{\lambda^2}
 \le e^{O_F(d)}\sum_{\varnothing\ne S\subseteq E}
                   n^{-r(S)}\rho^{-|S|}
 \le n^{-\eta+o(1)},\qquad
 \eta=\min\{\epsilon,3F\epsilon-1/2\}>0 .
\]
For a proper overlap use \(r(S)\ge|S|/2\), and for the diagonal use \(r(E)=(3F-1)/2\). One could apply Janson's inequality here
\cite[Theorem 8.2.2, equation (8.1)]{Zhao}. Instead we use the
second moment and repeated exposure, as in
\cite[Corollary 4.1.7 and Lemma 4.3.7]{Zhao}.
Repeat the whole construction with \(b\) independent batches,
each using probability \(\rho/b\) per colour, where the integer
\(b>2/\eta\) is fixed. Their union still couples inside the original
sample. In each batch the preceding calculation changes the bound
only by a constant depending on \(b,F\). Disjoint requests are
independent, so the variance of the count is bounded by the
corresponding \(\Delta_*\). Chebyshev gives probability at most
\(n^{-\eta+o(1)}\) of zero in one batch. Independence gives at most
\(n^{-b\eta+o(1)}\) of zero in every batch, enough to sum over
all \(n^2\) possible boundary patterns.
The witnesses with \(v=0\) give \(D\subseteq B-B\). All hypotheses of Proposition~\ref{recover} now hold simultaneously.
\end{proof}

The proof uses translations of individual faces. Requiring a single translate of a prescribed triangle would give only order \(n\theta^3\) expected trials before dimension losses. The larger triangulations have \((3F-1)/2\) parameters for \(3F\) required sites, which explains the different sampling exponent.

\section{Recovery after adversarial insertions and erasures}\label{sec:edits}

We now allow observations outside the section and do not assume that the identification of any observed point is given. The data are a finite set \(R\) of distinct group elements and its table of pair equalities. Put
\[
 d_R(h)=|\{z\in R:z+h\in R\}|,\qquad
 P_\tau=\{x\in R:|\{y\in R:d_R(y-x)\ge\tau\}|\ge\tau\}.
\]
Both tests use only the table, since two differences agree precisely when the corresponding cross sums agree. For nonempty \(P=P_\tau\), write \(U(P)\) for its anchored group, defined as in Proposition~\ref{recover}, and \([x]\) for the universal labels. If this group is free, regard it as a lattice in its real span. Form
\[
                 C_P=\tfrac1{24}\operatorname{conv}
                 \{[x]-[y]:x,y\in P\}.
\]
The pin does not affect the differences.

\begin{theorem}\label{edited}
Let \(C\) be a symmetric convex unit ball for a lattice \(\Lambda\) of rank \(d\ge1\) with \(\mu(C,\Lambda)\le1/100\). Let \(\sigma:\Lambda\to G\) be a homomorphism injective on \(6C\cap\Lambda\). Suppose
\[
 B=a+\sigma(C\cap\Lambda),\qquad N=|B|,\qquad
 |R\triangle B|\le e\le \frac{N}{10\cdot3^d}.
\]
At threshold \(\tau=N/(2\cdot3^d)\), the set \(P=P_\tau\) contains \(B\cap R\) and its anchored group identifies integrally with \(\Lambda\) by the true coordinate differences. Under this identification
\[
             C/20\subseteq C_P\subseteq C/4,\qquad
             |2C_P\cap\Lambda|\le |R|.
\]
At least \(N/(4\cdot81^d)\) origins \(x\in P\) each have at least \(N/(4\cdot81^d)\) labels in \([x]+C_P\).

If \(R\subseteq A\), \(|A|=n,\ |A+A|=Kn\) and \(|R|\ge n/(2K)\), then \(d=O(\log(2K))\). A finite search using the table, group operations and the values of \(n,K\) finds a progression of logarithmic rank, proper on its double, with at most \(n\) doubled parameters and polynomially many translates covering \(A\).
\end{theorem}

\begin{proof}
Write \(S\) for the clean sites, those of \(C\cap\Lambda\) whose images belong to \(R\). By the cell comparison in Section 5 every translate of \(sC\), \(s>0.01\), has site count between
\[
       N\left(\frac{s-0.01}{1.01}\right)^d
       \quad\text{and}\quad
       N\left(\frac{s+0.01}{0.99}\right)^d .
\]
In particular a translate of \(0.37C\) has more than \(3^{-d}N\) sites. Every lattice displacement \(h\) in \(1.25C\) has at least \(3^{-d}N-2e\) realizations in \(S\), by taking the upper endpoint in \(h/2+0.375C\). The same midpoint argument works for sums. For \(x\in S\), the region \(x/2+C/2\) gives at least \(3^{-d}N-e\) clean neighbours differing from \(x\) by elements of \(C\). Both bounds exceed \(\tau\). All clean observations survive.

For every \(x\in P\), at least one of its qualifying neighbours \(y\) is clean. Of the at least \(\tau\) observed edges with difference \(y-x\), at most \(2e\) use any inserted vertex. Hence \(y-x=w-z\) for some clean \(w,z\). The identity \(x+w=y+z\) lies entirely in \(P\). It places \(x\) at a unique coordinate in \(3C\cap\Lambda\) up to the common translation \(a\). By injectivity on \(6C\), the coordinate map respects every pair equality in \(P\).

\emph{The clean lattice.} Apply Proposition~\ref{recover} to \(S\) with \(r=0.9\). The displacement condition was verified above. Given \(u,v,u+v\in0.9C\cap\Lambda\), the three offsets \(0,u,u+v\) lie within \(0.6C\) of their centroid, by the triangle inequality. Thus the set of allowable origins contains a translate of \(0.4C\). Fewer than its site count are forbidden by the at most \(3e\) failures at the three positions. One clean triangle witnesses additivity for every target.

To check connectivity, from a site \(x\in S\) of norm \(t\ge0.48\) move to a clean site in
\[
                  (1-0.48/t)x+0.37C.
\]
This stays inside the body, decreases the norm by at least \(0.11\) and costs a step at most \(0.85\). Two sites of norm below \(0.48\) connect via a clean site within \(0.37\) of their midpoint. Thus the clean anchored group is \(\Lambda\). Pin at a clean point. The map from that group to \(U(P)\) is surjective by the signed triples and has a left inverse by the coordinate map. This proves the integral assertion.

\emph{The window.} Since all coordinates lie in \(3C\), the upper inclusion follows. Every lattice displacement in \(1.25C\) occurs between clean points. Their convex hull contains \(1.23C\). Indeed, at a maximizer \(u\in C\) of a given linear functional, round \(1.24u\) to a lattice point with norm error at most \(0.01\). Its value is at least \(1.23\) times the maximum on \(C\). This proves the lower inclusion by separation. The upper count is at most \((0.51/0.99)^dN<N-e\).

Pack disjoint open translates of \(C/80\) maximally at sites in \(S\). There are at most \(81^d\), and translates of \(C/40\) about the same centres cover \(S\). Assign each site to one covering cell. Cells of occupancy below \(N/(4\cdot81^d)\) account for at most \(N/4\) sites altogether. Every other site sees all points of its cell in its translate of \(C_P\), since their differences lie in \(C/20\).

\emph{Finding a cover.} The surviving sums give
\[
       Kn\ge (1.24/1.01)^d N,\qquad N\ge n/(2.2K).
\]
Sweep the integer thresholds from one through \(|R|\), which includes \(\lceil\tau\rceil\). For each nonempty candidate compute its anchored group by Smith normal form. Keep free groups of rank at most \(\log(2.2K^2)/\log(1.24/1.01)\) with at most \(n\) sites in the doubled window and injective evaluation there. Evaluation sends a pinned label to the corresponding physical difference. All tests are finite given group operations and equality. At the specified threshold evaluation agrees with \(\sigma\), so that candidate passes. Maximize the integer \(v\) for which at least \(v\) origins each have at least \(v\) hits. Then \(v\ge n(2K)^{-O(1)}\). One translate contains \(v\) original points. Their differences lie in the doubled window. Maximal disjoint translates of these points by elements of \(A\) give a cover by at most \(Kn/v\) translates of the doubled window. Finally the lattice sites of the double are covered by at most \(5^{\rk U(P)}\) translates of the original window by packing, as in Section 5.
\end{proof}

The successful threshold identifies the hidden lattice. Maximizing the number of hits guarantees the covering bounds, with no assertion that all maximizing thresholds recover the same lattice. Neither part uses the integer programming estimates of Section 2.

\subsection{Boxes with no mesh condition}
For an intact box with arbitrary extra observations the threshold can be read directly from the data, even when some axes have only three sites.

\begin{cor}
Suppose \(R\) contains \(B=a+\sigma(Q\cap\Z^d)\), where \(Q=\prod_i[-L_i,L_i]\) for positive integers \(L_i\), and \(\sigma\) is injective on the sites of \(6Q\). Put \(b=|R|\), \(N=|B|\), and take
\[
             \tau=b^2/(4|R-R|).
\]
If \(2(b-N)<\tau\), then \(P=P_\tau\) has anchored group \(\Z^d\), and \(C_*=\operatorname{conv}([P]-[P])/12\) has at most \(N\) doubled parameters. At least \(18^{-d}N\) origins each see at least \(18^{-d}N\) labels in their translate of \(C_*\).
\end{cor}
\begin{proof}
Since \(\tau\le b/4\), we have \(b\le2N\). The observed differences include all box differences. Hence
\[
 \tau\le\prod_i\frac{(2L_i+1)^2}{4L_i+1}\le\prod_i(L_i+1).
\]
Each box site has at least the last number of neighbours at displacements in \(Q\), each with at least that many realizations. Thus \(B\subseteq P\), and the signed-triple argument gives \(P\subseteq 2B-B\). All true coordinates in \(3Q\) respect pair equalities by injectivity on \(6Q\). In the intact box the unit increments are well defined by parallelograms and generate all labels by paths of grid edges. Every additional label is generated by its signed triple. The coordinate map sends these unit increments to the standard basis, proving integral recovery.

The difference hull lies between \(2Q\) and \(6Q\), so \(Q/6\subseteq C_*\) and \(2C_*\subseteq Q\). Every site of \(Q/6\) can be used as an origin with every displacement in \(Q/6\). There are at least \(18^{-d}N\) such sites since \(2\lfloor L_i/6\rfloor+1\ge L_i/6\). In the large-row setting of Theorem~\ref{edited}, \((5/3)^dN\le |B+B|\le Kn\) again gives logarithmic rank.
\end{proof}

\end{document}